\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Atomicity of the omega-club filter on countable subsets from a rank Berkeley cardinal},pdfauthor={Suhan Li},pdfkeywords={rank Berkeley cardinal, ZF, atomic filter, countable subsets, Lean}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\Pow}{\mathcal P}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\crit}{\operatorname{crit}}

\newcommand{\ran}{\operatorname{ran}}
\newcommand{\Sc}{\operatorname{scott}}
\newcommand{\Hartogs}{\operatorname{hartogs}}
\newcommand{\eqv}{\mathrel{\equiv}}
\title{Atomicity of the \texorpdfstring{$\omega$}{omega}-club filter on countable subsets from a rank Berkeley cardinal}
\author{Suhan Li}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Working in $\ZF$, we prove that if there is a rank Berkeley cardinal, then for every sufficiently large regular cardinal $\delta$ the filter on $[\delta]^\omega$ generated by $[C]^\omega$, where $C$ is an $\omega$-closed unbounded subset of $\delta$, is proper and atomic. Here $[C]^\omega$ consists of all countably infinite subsets of $C$. This gives a positive answer to Question 5.1 of Gabriel Goldberg's \emph{Measurable cardinals and choiceless axioms}. The proof uses pointwise fixation of the actual quotient, a uniform Scott-rank bound, reflection of quotient coverage to a small rank, and a choice-free common-club argument. A companion Lean 4 development verifies the conclusion in arbitrary models of $\ZF$ under the internal rank Berkeley hypothesis; the final theorem does not assume the reflection data, choice, or the unboundedness of regular cardinals as additional hypotheses.
\end{abstract}

\section{Introduction}
Goldberg's theory of choiceless large cardinals provides substitutes for
several uses of the Axiom of Choice, including the atomicity of certain
filters on ordinals. Question 5.1 of \cite{Goldberg} concerns the
corresponding filter on countable subsets. The domain of this filter
need not be well-orderable.

All mathematics below is in $\ZF$. For a regular uncountable cardinal
$\delta$, let $X_\delta=[\delta]^\omega=\{x\subseteq\delta:x\cong\omega\}$.
A set $C\subseteq\delta$ is an \emph{$\omega$-club} if it is unbounded and
contains all its limit points below $\delta$ admitting an increasing
cofinal sequence of length $\omega$. Put
\[
 F_\delta=\left\langle\{[C]^\omega:C\text{ is an }\omega\text{-club in }\delta\}\right\rangle .
\]
For a proper filter $F$ on $X$, a set $A\subseteq X$ is $F$-positive if it
meets every member of $F$. An $F$-atom is an $F$-positive set $B$ such that
the filter generated by $F\cup\{B\}$ is an ultrafilter. The filter is
atomic if every $F$-positive set contains an $F$-atom.

\begin{definition}
A nonzero cardinal $\lambda$ is rank Berkeley if, for every
$\gamma<\lambda\leq\alpha$, there is an elementary embedding
$e:V_\alpha\to V_\alpha$ with $\gamma<\crit(e)<\lambda$.
This is the rank Berkeley hypothesis of \cite[\S2.2]{Goldberg}.
The embeddings are set functions, not embeddings of the whole universe.
\end{definition}

\begin{theorem}[Main theorem]\label{main}
If there is a rank Berkeley cardinal, there is an ordinal $a$ such that
for every regular cardinal $\delta>a$, one has $\delta>\omega$ and
$F_\delta$ is proper and atomic.
\end{theorem}

\begin{corollary}[Goldberg, Question 5.1]\label{question}
Under the same hypothesis there exists a regular uncountable cardinal
$\delta$ for which $F_\delta$ is atomic.
\end{corollary}

The corollary uses the existence of arbitrarily large regular cardinals,
a consequence of rank Berkeley proved in \cite[Theorem 2.20]{Goldberg}.
In the accompanying formalization this consequence is itself proved
(Section \ref{regular}).

The essential argument is not to choose representatives of the quotient
independently. Instead, a reflected embedding provides a family meeting
every quotient class, while a common $\omega$-club makes equivalent
representatives agree literally on one large set. A further reflection
produces simultaneous membership patterns.

\section{Club filters and pointwise fixation}\label{club}
\begin{lemma}[Small intersections]\label{intersection}
Let $\delta>\omega$ be regular, and let $(C_i)_{i\in I}$ be a
set-indexed family of $\omega$-clubs in $\delta$. Suppose every function
$I\to\delta$ has bounded range. Then $\bigcap_{i\in I}C_i$ is an
$\omega$-club in $\delta$, with intersection taken inside $\delta$.
\end{lemma}
\begin{proof}
The empty family is immediate. Given $u<\delta$, recursively construct
a strictly increasing sequence $(u_n)_{n<\omega}$ starting above $u$.
At stage $n$, the function
$i\mapsto\min(C_i\setminus(u_n+1))$ has bounded range.
Take $u_{n+1}$ to be the supremum of these values and $u_n$, plus one.
Regularity gives $u_\omega=\sup_n u_n<\delta$.
For each $i$, the least points used in the construction form a cofinal
sequence in $u_\omega$, so $u_\omega\in C_i$. Thus the intersection
is unbounded. Its $\omega$-closure follows from the closure of each
$C_i$. Only least ordinals and suprema are selected.
\end{proof}

In particular, two $\omega$-clubs have an $\omega$-club intersection.
Every $\omega$-club contains a countably infinite subset, obtained
recursively by taking the least point above the previous one.
The given generators therefore constitute a filter base and their
generated filter is proper. Explicitly,
\[
 F_\delta=\{A\subseteq X_\delta:
  \exists C\ (C\text{ is an }\omega\text{-club and }[C]^\omega\subseteq A)\}.
 \tag{2.1}
\]
All recursions and subsets in this argument are internal to $\ZF$.

Set $F=F_\delta$, $X=X_\delta$, $P=\Pow(X)$. Write
$A\eqv_F B$ if $(\exists K\in F)\ A\cap K=B\cap K$.
This is equality modulo the dual ideal $I_F$ of $F$.
The actual quotient
\[
                 Q_\delta=\{[A]_F:A\in P\}=\Pow(X)/I_F
\]
is a set by Separation and Replacement. Nothing requires $X$ or this
quotient to be well-orderable.

\begin{lemma}[Fixing the quotient]\label{fixed}
Suppose $e:V_\xi\to V_\xi$ is elementary, $\xi$ is a sufficiently
high limit ordinal, $\delta>\omega$ is regular, $e(\delta)=\delta$,
and $\crit(e)>\omega$. Then $e(Q_\delta)=Q_\delta$ and
$e(q)=q$ for all $q\in Q_\delta$.
\end{lemma}
\begin{proof}
The definitions of $X_\delta,F_\delta,Q_\delta$ are absolute to all
sufficiently high limit ranks containing $\delta$: the needed powersets,
countable enumerations, functions and subsets have bounded rank.
Thus these objects are fixed as sets.

The closure-point set
$D=\{\beta<\delta:e[\beta]\subseteq\beta\}$ is closed unbounded in
$\delta$. For unboundedness one iterates strict upper bounds on the
images of earlier points, then takes the supremum at $\omega$;
regularity supplies each bound. If $\beta\in D$ has cofinality
$\omega$, continuity along an $\omega$-sequence gives $e(\beta)=\beta$.
Indeed $e(\beta)=\sup_n e(\beta_n)\leq\beta$ for a cofinal sequence,
and ordinal monotonicity gives the reverse inequality. In particular
$C=\{\beta<\delta:e(\beta)=\beta\}$ is unbounded, and continuity at
increasing $\omega$-limits shows that $C$ is an $\omega$-club.

If $x\in[C]^\omega$, an internal enumeration of $x$ by $\omega$
is sent to an enumeration of $e(x)$ with identical values, so
$e(x)=x$. For any $A\subseteq X$ and $x\in[C]^\omega$,
\[
                x\in A\quad\Longleftrightarrow\quad x\in e(A).
\]
Thus $A\eqv_F e(A)$; by elementarity
$e([A]_F)=[e(A)]_F=[A]_F$.
\end{proof}

For a set $A$, let $\Sc(A)$ be the least rank of an equinumerous set,
and let $T(A)$ be the set of all equinumerous sets of that least rank
(its Scott type). The definition is absolute to sufficiently high limit
ranks containing these objects. If $e(A)=e[A]$, then $A\cong e(A)$
and $e(T(A))=T(A)$. Furthermore, for every $Y\in T(A)$,
\[
                            e(Y)=e[Y]. \tag{2.2}
\]
In fact, apply $e$ to one bijection $Y\to A$. Fullness on $A$ and
injectivity of the image bijection imply fullness on $Y$. This is
a single-witness argument, not a choice function on the Scott type.

\begin{lemma}[Joint tail closure]\label{tail}
Assume that $\lambda$ is rank Berkeley. For each regular $\delta>\omega$,
each $\gamma<\lambda$ and every sufficiently high limit
$\alpha>\lambda$, there is an elementary $e:V_\alpha\to V_\alpha$
with $\gamma<\crit(e)<\lambda$ which fixes $Q_\delta$ pointwise,
fixes $T(Q_\delta)$ as a set, and satisfies (2.2) for all members
of $T(Q_\delta)$ simultaneously.
\end{lemma}
\begin{proof}
It suffices that both named sets belong to $V_\alpha$.
Suppose the conclusion fails and take the lexicographically least
counterexample tuple $(\lambda,\delta,\alpha,\gamma)$, considering
the ordinary rank Berkeley property at heights strictly above
$\lambda$ and requiring $\omega<\lambda$. The badness condition
is first-order, using the set satisfaction relation of a rank.

Choose a limit $V_\xi$ containing the tuple and the named witnesses,
reflecting the finite collection of formulas for rank membership,
satisfaction, exact quotient, Scott type and leastness of the bad
tuple. By rank Berkeley, choose an elementary self-map $e$ of $V_\xi$
with $\max(\omega,\gamma)<\crit(e)<\lambda$.
Elementarity and the reflected leastness fix all four ordinals.
Lemma \ref{fixed} and (2.2) give the asserted joint closure in the
high rank. Since $e(\alpha)=\alpha$, the restriction
$e\!\upharpoonright V_\alpha$ is an elementary self-map with the
same critical point and closure, contradicting the bad tuple.
The lower-rank satisfaction relation is transferred using the
reflected satisfaction formula. This construction does not assume
that an arbitrary embedding at the prescribed height fixes $\delta$.
\end{proof}

\section{Uniform Scott parameters}\label{uniformsec}

The next ingredient is the Scott-rank and almost extendibility
argument of Goldberg \cite[Theorem 2.9, Proposition 2.10 and
Lemma 2.11]{Goldberg}. We state the precise limit-rank consequence
used here and explain the uniformity.

\begin{proposition}[Uniform closed parameters]\label{uniform}
Assume rank Berkeley. There is a limit ordinal $\theta>\omega$,
chosen independently of $\delta$, such that for every regular
$\delta>\omega$ there are $B\in V_\theta$ and a bijection
$b:B\to Q_\delta$ with this property: for every sufficiently high
limit $\nu>\theta$, there exists an elementary map
$h:V_\nu\to V_\zeta$ with
\[
                   h(\theta)>\nu,\qquad h(B)=h[B].
 \tag{3.1}
\]
No condition on the critical point of $h$ is needed below.
\end{proposition}

\begin{proof}
Call a parameter $A$ tail-closed for $\lambda$ if there is a cutoff such that, for each
$\gamma<\lambda$, at every limit rank above it containing $A$ and $\lambda$ there is
a rank self-embedding with critical point in $(\gamma,\lambda)$
and full on $A$ (that is, $e(A)=e[A]$).
Lemma \ref{tail} supplies this property for the actual quotient.

We recall the uniformity argument from \cite[\S2.2]{Goldberg},
using limit ranks throughout. For a given fixed ordinal $\gamma$
and an eligible Scott type $T=T(A)$, there are unboundedly many
thresholds $\tau$ with the following joint property at every
higher limit rank containing the parameters: there is an upward
elementary map fixing $\gamma,T$, full on every member of $T$,
and mapping $\tau$ above the source height; moreover every
parameter in the higher rank lies in the range of a downward
elementary map from a limit rank of height less than $\tau$,
fixing $\gamma$.

Here is the least-failure argument from
\cite[Lemma 2.4 and Proposition 2.10]{Goldberg}.
If the joint thresholds were bounded, take the least bad $\gamma$
and the least cutoff $d$ beyond which all thresholds fail.
By ordinal recursion define $\tau_i$ to be the least ordinal
greater than $d$ and greater than a failure height for every
earlier $\tau_j>d$. Collection ensures existence of such a
bound. A high limit rank can contain all recursion values for
$i<\lambda$, and reflect the defining formulas. There, take
a tail-closed self-embedding $e$ with critical point $k>\omega$.
It fixes the Scott type by (2.2), and fixes $\gamma,d$ by leastness.
The recursion is preserved. The value $e(\tau_k)=\tau_{e(k)}$
bounds a failure height $\nu$ for the earlier value $\tau_k$;
in particular $\tau_k<\nu<e(\tau_k)$. But the restriction
$e\!\upharpoonright V_\nu$ is an upward witness. For any
$p\in V_\nu$, this restriction is also a downward witness for
$e(p)$ at threshold $e(\tau_k)$, since its source height is
$\nu<e(\tau_k)$. Reflecting that existential formula gives a
downward witness at threshold $\tau_k$ for $p$. This contradicts
failure at $\nu$. No class choice is involved.

For fixed $\gamma$ the joint property persists at larger
thresholds: the upward image is still higher, and a downward
source below the smaller bound is also below the larger one.
For any set of eligible types, Collection gives a simultaneous
bound for every $\gamma$ in a prescribed initial segment.
Recursing in strictly increasing thresholds and taking their
supremum gives a common threshold for every $\gamma$ below it.
The sequence may have any prescribed infinite regular length,
and the supremum then has that length as cofinality.
These arguments are the tail, limit-height version of the
cited extendibility construction.

We next show why a set of eligible Scott types suffices.
The quantitative Scott bound \cite[Lemma 2.11]{Goldberg}
says, in its limit-rank form, that if $e$ is full on $A$
and $\kappa$ is an almost-supercompact bound with
$\cf(\kappa)\geq\crit(e)$, then $\Sc(A)<\kappa$ when the rank
is high enough. Here an almost-supercompact bound means that
for each $\gamma<\kappa$, every higher limit rank, and every
parameter in it, there is a downward elementary map from a
limit rank below $\kappa$ fixing $\gamma$ and having that
parameter in its range.

The proof uses the set of Scott ranks of subsets of $A$.
Every subset is full under $e$ and equinumerous with its image.
The spectrum is thus fixed pointwise; its increasing
enumeration shows that its order type is less than $\crit(e)$.
Otherwise the least moved ordinal would be moved in the
enumeration of a pointwise fixed set. The portion of the
spectrum below $\kappa$ consequently has an upper bound
$\xi<\kappa$ strictly above its members. Downward reflection
puts $A$ in the range of a map from a rank below $\kappa$
fixing $\xi$. The inverse image of $A$ is equinumerous with
a subset of $A$ and has rank below $\kappa$, so its Scott
rank is below $\xi$. Elementarity and absoluteness of
Scott-rank computations in limit ranks give $\Sc(A)<\kappa$.

The parameter $\omega$ is tail-closed. Applying the joint
threshold argument to its Scott type yields almost-supercompact
bounds of each prescribed infinite regular cofinality.
Critical points of high rank self-embeddings are regular:
a shorter cofinal sequence would be preserved on its domain
and values, contrary to movement of the critical point.
Hence for every $k<\lambda$ there is an almost-supercompact
bound with cofinality at least $k$. By Collection over the
ordinals below $\lambda$, a supply of such calibrated
bounds is bounded by a single ordinal $\rho$.
For any tail-closed $A$, choose a high limit rank and a
self-embedding full on $A$, and use the calibrated bound at
its critical point. The quantitative Scott bound now shows
$\Sc(A)<\rho$. Each eligible Scott type is therefore the
type of a member of $V_\rho$. Replacement and Separation
show that the eligible Scott types form a set.

Choose a simultaneous threshold $\theta$ above the rank of this
set and above $\omega$. The exact Scott type $T(Q_\delta)$
belongs to $V_\theta$ for every later regular $\delta$, and has
a nonempty family of equinumerous representatives there.
Take one such $B$ and one bijection $b:B\to Q_\delta$.
The upward property with $\gamma=\omega$ gives (3.1).
The source is a limit rank and the assertion that every element
has a containing set in the rank transfers to the target, so
the target is a limit rank as well.
\end{proof}

\section{Reflecting actual quotient coverage}\label{reflectsec}

Fix $\theta$ from Proposition \ref{uniform}, and choose a regular
\[
             \delta>\max(\omega,\theta,\Hartogs(\Pow(V_\theta))).
 \tag{4.1}
\]
The Hartogs ordinal $\Hartogs(S)$ is the least ordinal not
injecting into $S$.

\begin{lemma}[Small-rank index bound]\label{hart}
For $\beta<\theta$, every function $V_\beta\to\delta$ has bounded range.
\end{lemma}
\begin{proof}
A cofinal range $R\subseteq\delta$ has order type $\delta$ by regularity.
A map with such a range would thus yield a surjection
$V_\beta\to\delta$. Its distinct fibres inject $\delta$ into
$\Pow(V_\beta)\subseteq\Pow(V_\theta)$, contrary to (4.1).
\end{proof}

Put $X=X_\delta$, $F=F_\delta$, $P=\Pow(X)$, $U=\Pow(P)$,
$Q=Q_\delta$ and let $\mathcal D$ be the set of all $\omega$-clubs
in $\delta$. They belong to one sufficiently high limit rank
$W=V_\alpha$. Choose a higher limit $\nu>\alpha$ containing the
bijection $b:B\to Q$ of Proposition \ref{uniform}, and choose
$h:V_\nu\to V_\zeta$ as in (3.1). In particular
\[
           h(Q)=h(b)[h(B)]=h(b)[h[B]]=h[Q]. \tag{4.2}
\]
Classes in the image quotient are covered by image classes,
even though not every event in a class is an image event.

\begin{lemma}[One reflected graph]\label{frame}
There are a limit $\beta<\theta$, a set graph
$\pi:V_\beta\to W$, and sets $Y,E,P_0,U_0\in V_\beta$ such that:
\begin{enumerate}
\item $P_0=\Pow(Y)$, $U_0=\Pow(P_0)$, and
$\pi(Y)=X$, $\pi(E)=F$, $\pi(P_0)=P$, $\pi(U_0)=U$;
\item $\pi$ preserves and reflects the bounded tests needed below:
membership, equivalence modulo a filter, agreement on a set,
existence and validity of a transversal, and the two bounded
avoidance predicates of Section \ref{atomicsec};
\item for every $A\in P$ some $a\in P_0$ satisfies
$A\eqv_F\pi(a)$;
\item for each $e\in E$, $\pi(e)\in F$, and some $c\in V_\beta$
satisfies $\pi(c)\in\mathcal D$ and $[\pi(c)]^\omega\subseteq\pi(e)$.
\end{enumerate}
The graph and all displayed sets are in the same universe.
\end{lemma}
\begin{proof}
In $V_\zeta$ use the restriction $g=h\!\upharpoonright W$ into
$h(W)$. Its graph and the needed set parameters lie in the target
limit rank, and its source height $\alpha$ is below $h(\theta)$.
The rank and powerset statements, named images, and the bounded
tests hold for this restriction.

For coverage, every $A'\in h(P)$ lies in a class $q'\in h(Q)$.
By (4.2) there is $q\in Q$ with $h(q)=q'$. For a single
$a\in q$, one has $h(a)\in q'$ and hence
$A'\eqv_{h(F)}h(a)$. This is a bounded assertion about the class
table, with $a\in P\subseteq W$. For the club lifts, each
$e\in F$ has a witness $C\in\mathcal D$ with
$[C]^\omega\subseteq e$ by (2.1). Moving it gives
$h(C)\in h(\mathcal D)$ and
$\{x\in h(X):x\subseteq h(C)\}\subseteq h(e)$.
Both $C$ and $e$ are in the domain of $g$.

Reflect the existence of this single witness through $h$, using
parameters $(\theta,W,X,F,P,U,\mathcal D)$.
The witness formula asks for a rank $V_\beta$ with $\beta<\theta$,
a set graph to $W$ satisfying the finite bounded tests, and
preimages of the named sets satisfying class coverage and
club lifts. The tests and coverage assertions are bounded by
the named ranks and sets. Rank calculation is absolute in limit
ranks, and the graph obtained through reflection is an actual
set. The reflected powersets computed in the lower limit rank
are the true powersets of their arguments. This gives the required
graph without assuming closure of the downward embedding on an
uncontrolled parameter, and without choosing representatives in
every class.
\end{proof}

\begin{lemma}[One common large set]\label{common}
The data of Lemma \ref{frame} give an $F$-large set
$K=[C]^\omega$ for an $\omega$-club $C\subseteq\delta$, with
$K\subseteq\pi(e)$ for all $e\in E$.
\end{lemma}
\begin{proof}
Form the actual set of clubs
$\mathcal A=\{C\in\mathcal D:\exists c\in V_\beta\ \pi(c)=C\}$.
Every function $\mathcal A\to\delta$ pulls back to a
function $V_\beta\to\delta$ using the graph of $\pi$ and a fixed
default value off $\mathcal A$. Its range contains that of the
original function, and is bounded by Lemma \ref{hart}.
By Lemma \ref{intersection}, the intersection $C$ of all clubs
in $\mathcal A$ is an $\omega$-club. Put $K=[C]^\omega$.
The club lifts show $K\subseteq\pi(e)$ for all $e\in E$.
No choice of one club from each fibre has been made.
\end{proof}

\section{Atomicity by a reflected transversal}\label{atomicsec}

\begin{proposition}\label{atomic}
The data of Lemmas \ref{frame} and \ref{common} imply that $F$ is atomic.
\end{proposition}
\begin{proof}
\emph{Construction of a transversal.}
For the lower data, $a\eqv_E a'$ means agreement on some member of
$E$. Let $H=\{\pi(a):a\in P_0\}$, a set that meets every
upper equivalence class by coverage. If
$\pi(a)\eqv_F\pi(a')$, reflect the equivalence, obtaining
$e\in E$ on which $a,a'$ agree. Moving this agreement shows
that $\pi(a),\pi(a')$ agree on $\pi(e)$ and hence on $K$.
Consequently
\[
                      R=\{K\cap H':H'\in H\}
\]
meets each upper class exactly once. Intersection with $K\in F$
preserves the class; equivalent image events agree on $K$.
No choice of representatives has been used.

Existence of a transversal is bounded in parameters $P,F,U$:
quantify over candidates in $U$ and events in $P$, with witnesses
of agreement in $F$. Reflect it to obtain a transversal $S\in U_0$.
Then $\pi(S)$ is an upper transversal. Moreover,
\[
                          \pi(S)=\pi[S]. \tag{5.1}
\]
Indeed for $A\in\pi(S)$, use coverage to find $a\in P_0$ with
$A\eqv_F\pi(a)$ and a representative $s\in S$ of the lower
class of $a$. Then $\pi(s)\in\pi(S)$ is equivalent to $A$,
so uniqueness gives $\pi(s)=A$. The opposite inclusion is
membership preservation.

\emph{Every realized pattern is positive.}
Fix $x\in K$ and form by Separation
$D_x=\{s\in S:x\in\pi(s)\}\in U_0$.
This uses the set graph, and does not require $x$ in the lower
rank. By (5.1) and membership reflection,
\[
           A\in\pi(D_x)\quad\Longleftrightarrow\quad x\in A
                   \qquad(A\in\pi(S)). \tag{5.2}
\]
Define the actual upper pattern
\[
 T_x=\{y\in X:\forall A\in\pi(S)\
                         (y\in A\ \Longleftrightarrow\ x\in A)\}.
\]
If it were not positive, a $C\in F$ would avoid it. By (5.2)
this is the bounded assertion
\[
  \exists C\in F\ \forall y\in C\
   \neg[\forall A\in\pi(S)\ (A\in\pi(D_x)\leftrightarrow y\in A)].
 \tag{5.3}
\]
Reflect (5.3) to obtain a lower witness $c\in E$ and push up its
bounded avoidance predicate. Then $\pi(c)$ avoids the upper
pattern of $x$, but $x\in K\subseteq\pi(c)$ by Lemma \ref{common}.
This contradiction proves positivity of $T_x$.

\emph{An atom below any positive set.}
Given $A\subseteq X$ positive, let $B\in\pi(S)$ represent its class,
and let $C\in F$ be an agreement set. Choose
$x\in A\cap C\cap K$. Then $x\in B$.
The set $T=A\cap T_x$ is positive: for every $G\in F$,
there is $y\in T_x\cap G\cap C$ by positivity of $T_x$;
the pattern gives $y\in B$ and agreement gives $y\in A$.
For an arbitrary $V\subseteq X$, choose its representative
$V'\in\pi(S)$ and an agreement set $G\in F$. All points
of $T$ agree on membership in $V'$. Hence on $T\cap G$ they
all lie in $V$ or all lie in its complement. The filter
generated by $F\cup\{T\}$ decides every subset of $X$ and is
proper by positivity. Thus it is an ultrafilter and $T$ is
an $F$-atom below $A$.
\end{proof}

Combining Proposition \ref{atomic} with (4.1) establishes
Theorem \ref{main}. The threshold is independent of the
later regular cardinal.

\section{The regular-cardinal supply}\label{regular}

An eventual result is not sufficient by itself in $\ZF$.
Unbounded regulars follow from Goldberg
\cite[Theorem 2.20]{Goldberg}. We give the direct route used in
the accompanying Lean proof.

\begin{lemma}[No large ordinal image of a low rank]\label{nosurj}
If $\eta$ is an almost-supercompact bound in the limit-rank
sense of Section \ref{uniformsec}, $\beta<\eta$, and $\tau\geq\eta$
is an ordinal, then no surjection $V_\beta\to\tau$ exists.
\end{lemma}
\begin{proof}
Suppose such a surjection exists. Choose a limit ordinal
$\sigma>\Hartogs(\Pow(V_\beta))$. Downward reflection from a
high limit rank gives $\pi:V_\xi\to V_\alpha$ with $\xi<\eta$,
fixing $\beta$ and $\sigma\in\ran(\pi)$.
Write $\bar\sigma<\xi$ for its nonzero preimage. Composing the
supposed surjection with a map from $\tau$ onto $\bar\sigma$,
given by the identity where defined and one default value
elsewhere, gives a surjection $V_\beta\to\bar\sigma$.
Its graph belongs to $V_\xi$ since both sets do and $\xi$ is
limit. Applying $\pi$ fixes $V_\beta$ as a set and gives a
surjection $V_\beta\to\sigma$, contrary to the Hartogs bound
by the distinct-fibres argument.
\end{proof}

\begin{lemma}[Section bound]\label{sections}
Let $\eta\leq\kappa<\mu$ be ordinals, with $\kappa,\mu$ infinite
initial ordinals. If no ordinal $\tau\geq\eta$ is a surjective
image of $A$, then $A\times\kappa$ does not surject onto $\mu$.
\end{lemma}
\begin{proof}
If $f:A\times\kappa\twoheadrightarrow\mu$, each section
$S_i=f[A\times\{i\}]$, $i<\kappa$, has order type $<\eta$:
its canonical increasing enumeration converts its surjection
from $A$ into a surjection onto its order type. Send $y<\mu$
to the pair of the least $i$ with $y\in S_i$ and the rank of
$y$ in that section. This is an injection
$\mu\to\kappa\times\eta\subseteq\kappa\times\kappa$.
The cardinal square of an infinite well-ordered cardinal
equals that cardinal in $\ZF$, contradicting $\kappa<\mu$.
\end{proof}

\begin{proposition}\label{unbounded}
If there is a rank Berkeley cardinal, every ordinal is below
a regular cardinal.
\end{proposition}
\begin{proof}
The joint threshold construction for the tail-closed parameter
$\omega$ in Section \ref{uniformsec} gives arbitrarily large
almost-supercompact bounds $\eta$. Given $a$, choose such an
$\eta>a,\omega$ and an infinite cardinal $\kappa>\eta$.
Set $\mu=\kappa^+$ and $\gamma=\cf(\mu)$.

Suppose $\gamma<\eta$ and $f:\gamma\to\mu$ is increasing cofinal.
Downward reflection of the tuple $(\kappa,\mu,f)$ gives a map
$\pi:V_\beta\to V_\alpha$ with $\beta<\eta$, fixing $\gamma$,
and containing the tuple in its range. Write
$(\bar\kappa,\bar\mu,\bar f)$ for its preimage.
For any $y<\mu$, choose $i<\gamma$ with $y<f(i)$.
Embeddings do not decrease ordinals, so
\[
             y<f(i)\leq f(\pi(i))=\pi(\bar f(i))<\mu.
\]
Every nonzero ordinal below $\kappa^+$ is a surjective image
of $\kappa$. A graph witnessing a surjection onto
$f(\pi(i))$ is in the target limit rank. Reflect its existence
with parameters $\bar\kappa,\bar f(i)$, obtaining $s\in V_\beta$
such that $\pi(s)$ maps $\kappa$ onto $f(\pi(i))$.
For some $u<\kappa$ one has $\pi(s)(u)=y$.

The set graph $\pi$ now defines a surjection
$V_\beta\times\kappa\to\mu$: evaluate $\pi(s)(u)$ whenever
$\pi(s)$ is a function from $\kappa$ to an ordinal below
$\mu$, and assign $\kappa$ otherwise. This is a single actual
function, and the preceding argument proves it is onto.
Lemmas \ref{nosurj} and \ref{sections} forbid this surjection.
Therefore $\cf(\mu)\geq\eta>a$. The cofinality of a limit
ordinal is a regular cardinal in $\ZF$, proving the claim.
\end{proof}

Together with Theorem \ref{main}, Proposition \ref{unbounded}
gives Corollary \ref{question}.

\section{Formal verification and scope}\label{leansec}
The complete Lean 4 development is publicly available at
\begin{center}
\url{https://github.com/Infinilux/goldberg-q5-1}.
\end{center}
The version cited here is commit
\href{https://github.com/Infinilux/goldberg-q5-1/commit/988b4c1350d4914679aff3990f533614d44fd081}{\texttt{988b4c1}}.
It uses Lean 4.36.0 and YesMetaZFC \cite{YesMetaZFC},
pinned at \href{https://github.com/lanxinge/YesMetaZFC/tree/fdf328e5e071457225cbe981b98f7091b7e341b5}{\texttt{fdf328e5}}.
The main theorem, defined in \texttt{Goldberg/Answer.lean}, is
\begin{center}\texttt{Goldberg.Internal.question\_5\_1}\end{center}
Given a model of $\ZF$ with
an internal rank Berkeley cardinal, it proves existence of
an internal $\omega$ and a regular uncountable cardinal
$\delta$ with the exact countable subset space, exact generating
family, least generated filter, properness and atomicity.
It does not assume a frame, a transversal, a uniform rank bound,
or the unboundedness of regular cardinals.

The key checked declarations, all in the namespace
\texttt{Goldberg.Internal}, are as follows:
\begin{center}\small
\begin{tabular}{p{0.39\linewidth}p{0.53\linewidth}}
\hline
Mathematical stage & Lean declaration\\
\hline
Clubs and properness &
\texttt{omegaClub\_intersection}, \texttt{presentation\_proper}\\[2pt]
Actual quotient and Scott-tail closure &
\texttt{exactQuotient\_exists}, \texttt{quotientScott\_tailClosed}\\[2pt]
Uniform Scott bound and $\theta$ &
\texttt{uniform\_small\_parameters}, \texttt{quotient\_common\_theta}\\[2pt]
Reflection and atomicity &
\texttt{direct\_frame\_from\_smap}, \texttt{atomic\_of\_closed\_smap}\\[2pt]
Regular-cardinal supply &
\texttt{unbounded\_regulars\_of\_rankBerkeley}\\[2pt]
Main result &
\texttt{eventual\_of\_rankBerkeley}, \texttt{question\_5\_1}\\
\hline
\end{tabular}
\end{center}

The formal proof uses model-internal $\omega$-sequences,
set graphs, powersets, satisfaction and rank segments.
It requires neither external well-foundedness nor standardness
of the model. When a meta-level Lean function reads the values
of a graph, the graph itself is an actual set of the model.
Lean's meta-theoretic \texttt{Classical.choice} is not the
object-level Axiom of Choice.

At the cited commit, a clean build completed 810 Lake jobs,
all 73 declaration-specific axiom audits passed, and the fresh
kernel replay of the complete root module succeeded.
The main theorem uses only the standard Lean principles
\texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}; no \texttt{sorry} or additional project
axioms occur in the checked source.
Reproduce the checks with the pinned toolchain:
\begin{verbatim}
lake build
lake env lean -DwarningAsError=true Audit.lean
lake env leanchecker --fresh Goldberg
\end{verbatim}
Alternatively run \texttt{python check.py --replay}.
The audit includes the existential main theorem and the actual
regular-cardinal supply, not just earlier conditional reductions.

The result is a model-internal implication; it does not assert
that rank Berkeley cardinals are consistent with $\ZF$, and
does not settle the consistency of Reinhardt cardinals.
Independent scrutiny of the mathematical argument, formal
definitions and correspondence of the statements is welcome.

\paragraph{AI-use disclosure.}
Generative AI tools were used extensively under human direction
to develop and check arguments, implement the Lean proof, and
prepare the text. The manuscript is primarily AI-generated.
The machine verification reported above refers to the pinned
build, axiom audit and fresh kernel replay; it is not independent
human peer review. No AI system is listed as a contributor.
No priority claim is made.


\begin{thebibliography}{9}
\bibitem{Goldberg}
G.~Goldberg, \emph{Measurable cardinals and choiceless axioms},
Annals of Pure and Applied Logic \textbf{175} (2024), no.~1,
Article 103323.
\href{https://doi.org/10.1016/j.apal.2023.103323}{doi:10.1016/j.apal.2023.103323}.
Preprint \href{https://arxiv.org/abs/2106.05916}{arXiv:2106.05916}.
\bibitem{YesMetaZFC}
\emph{YesMetaZFC}, Lean 4 formalization library,
\url{https://github.com/lanxinge/YesMetaZFC},
pinned revision \texttt{fdf328e5e071457225cbe981b98f7091b7e341b5}.
\end{thebibliography}
\end{document}